\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{upquote,lmodern,amsmath,amssymb,amsthm,booktabs,microtype}
\usepackage[margin=1in]{geometry}
\usepackage{xcolor}
\usepackage[colorlinks=true,allcolors=blue!50!black]{hyperref}
\hypersetup{pdftitle={Bold Play with a House Limit: The Rational House-Limit Conjecture and Two Problems of Heath, Pruitt and Sudderth (1972)},
 pdfauthor={Christopher D. Long},pdfsubject={Subfair red-and-black and the rational house-limit conjecture},
 pdfkeywords={red-and-black, bold play, house limit, gambling theory, stochastic control, Hausdorff dimension, rational house-limit conjecture}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{prop}[theorem]{Proposition}
\newcommand{\D}{\mathcal D}
\newcommand{\B}{\mathcal B}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:#1}}
\title{Bold Play with a House Limit:\\
 The Rational House-Limit Conjecture\\
 and Two Problems of Heath, Pruitt and Sudderth (1972)}
\author{Christopher D. Long}
\date{15 December 2026}

\begin{document}
\maketitle
\begin{abstract}
Heath, Pruitt and Sudderth asked in 1972 whether, for each house
limit between one third and one half of the target, a fixed first
wager at a fixed fortune can improve on bold play for all sufficiently
small win probabilities. They also asked whether the fortunes at which
bold play is optimal form a null set for some subfair win probability.
We answer both questions affirmatively. For every rational limit in
this range and every $0<p_0<1/2$, one pair works throughout $0<p\le p_0$.
For every real limit below one half with nonintegral reciprocal, the
optimal set has upper box dimension less than one at every subfair
probability. We also prove the rational house-limit conjecture of
Chen, Chung, Hsiau and Yao. The proof compares leading coefficients
of local increments of the success probability. For $7/15<L<1/2$ with $1-2L$ nondyadic,
a binary construction gives fortunes at which every sufficiently small
stake reduction works simultaneously for all $0<p<1/2$.
\end{abstract}

\section{Two problems from 1972}
In red-and-black a player tries to reach or exceed a target fortune of
$1$ before going broke. At a fortune $0<f<1$, the player chooses a stake
$0\le s\le\min(f,L)$, where $L>0$ is the house limit in units of the target.
The next fortune is $f+s$ with probability $p$ and $f-s$ with probability
$q=1-p$. The outcomes are independent and stakes may depend on the past.
The game is \emph{subfair} when $0<p<1/2$, as we assume throughout.
The \emph{bold} stake is the largest permitted stake that avoids overshooting,
\[
 b(f)=\min\{f,1-f,L\}.
\]
Write $Q=Q_{L,p}$ for the probability of success under bold play and
$\B=\B_{L,p}$ for the set of fortunes at which no strategy
has greater success probability. A smaller
first stake $0<s<b(f)$ followed by bold play improves on bold play precisely when
\begin{equation}\label{gain}
 pQ(f+s)+qQ(f-s)>Q(f).
\end{equation}

The endpoints $L=1/3$ and $L=1/2$ both give optimal play at every
fortune, by Wilkins \cite{W} and Dubins and Savage \cite[Ch.~5]{DS}, respectively.
Heath, Pruitt and Sudderth \cite[p.~555]{HPS} also credit Dvoretzky with an
independent unpublished proof for reciprocal limits.
Heath, Pruitt and Sudderth asked what happens strictly between them.

\paragraph{The small-probability conjecture.}
Heath, Pruitt and Sudderth \cite[p.~556, remark after Theorem~1]{HPS}
conjectured that for every $1/3<L<1/2$ one can choose $f$ and $s$
so that \eqref{gain} holds for all sufficiently small positive $p$.
The pair must be chosen before $p$ is known. They proved this for
irrational limits in the interval and for infinitely many rational ones.

\paragraph{The measure-zero question.}
For $0<L<1/3$ with $1/L$ nonintegral, the same authors proved that
$\B_{L,p}$ has Lebesgue measure zero for at least one subfair $p$.
They asked whether this remains true for $1/3<L<1/2$
\cite[p.~559, remark after Theorem~2]{HPS}. The set need not be empty. From $1/3$ or $2/3$, uncapped bold play
uses only stakes of $1/3$ until absorption, so every cap in this range
preserves its optimality at both fortunes.

\subsection{Main results}
Theorem~\ref{uniform} completes the 1972 conjecture by treating the
rational limits. Together with the irrational case proved in \cite{HPS},
it gives the original conclusion for every $1/3<L<1/2$. In the rational
case the upper endpoint of the probability range can be prescribed in advance.

\begin{theorem}[One pair for a range of probabilities]\label{uniform}
Let $1/3<L<1/2$ be rational. For every $0<p_0<1/2$ and $\delta>0$
there are rational numbers $L<f<1-L$ and $0<s<L$ with $L-s<\delta$
such that \eqref{gain} holds for every $0<p\le p_0$.
\end{theorem}

In the special case $L=2/5$,
Heath, Pruitt and Sudderth \cite[p.~560]{HPS} gave the pair
$f=303/640$, $s=255/640$ that works throughout $0<p<1/2$.
For all $7/15<L<1/2$ with $1-2L$ nondyadic, even irrational $L$,
Proposition~\ref{binary} gives a single fortune and a whole interval of
first wagers that work simultaneously for all $0<p<1/2$. The general
rational assertion in Theorem~\ref{uniform} allows the pair to depend on $p_0$.

\begin{theorem}[Size of the optimal set]\label{dimension}
For every real $0<L<1/2$ with $1/L\notin\mathbb Z$ and every
$0<p<1/2$,
\[
 \overline{\dim}_{\mathrm B}\B_{L,p}<1.
\]
Outside a set of upper box dimension less than one, a player can
strictly improve on bold play by changing at most one stake along each
sample path. For rational $L$ the exceptional set can be taken uniformly
porous. Nevertheless $\dim_{\rm H}\B_{L,p}\to1$ as $L\uparrow1/2$, uniformly in $p$.
\end{theorem}

In particular, $\B_{L,p}$ has Lebesgue measure zero for \emph{every}
subfair $p$ in the setting of the 1972 question. The dimension bound
also strengthens the measure-zero results for smaller limits
\cite[Theorem~2]{HPS}, \cite[Theorem~8]{H}. Hughes \cite[p.~10]{H} lists the range above $1/3$ as open.

\paragraph{The rational house-limit conjecture.}
Chen, Chung, Hsiau and Yao \cite[p.~1025, Conjecture~1]{C} asked whether
bold play fails somewhere for \emph{each} subfair $p$ and each rational
limit below $1/2$ with nonintegral reciprocal. Here the pair may depend on $p$. For such $L=a/b$ in lowest terms they proved this
when $b\bmod a$ is even, and for $b=2a+1$ when the order of $2$ modulo
$b$ is less than $2a$ \cite[Theorems~1 and~2]{C}. They also checked
five individual caps symbolically \cite[Table~1]{C}. Hughes
\cite[Theorems~2--4, 6 and~7]{H} gives further families and describes an
obstruction to the reachability method. His preprint reports exact
checks of all 338 eligible caps through denominator 50.

\begin{theorem}[Classification of house limits]\label{main}
For every rational $0<L<1/2$ with $1/L\notin\mathbb Z$ and every
$0<p<1/2$, there are rational $L<f<1-L$ and $0<s<L$ satisfying
\eqref{gain}, with $L-s$ arbitrarily small. Consequently, for each
$0<p<1/2$ and real $L>0$, bold play is optimal at every fortune if and only if
\[
 L\ge1/2\qquad\text{or}\qquad 1/L\in\mathbb Z.
\]
\end{theorem}

\subsection{Idea of the proof}
We first prove Theorem~\ref{main}, using Dubins and Savage \cite{DS},
Wilkins \cite{W} and Schweinsberg \cite[Theorem~1]{S} for the known cases.
In particular, Schweinsberg proved nonoptimality somewhere for every
irrational $0<L<1/2$ at every subfair probability.
Schweinsberg's method \cite[Proposition~1 and \S2.5]{S} compares two fortunes $x$ and $x+2L$ according
to whether bold play can reach $1-L$ from each of them. It applies when
only the lower fortune can reach $1-L$. If $b=2a+1$ and the order is $2a$, this distinction is impossible
\cite[Proposition~1]{C}. We compare the leading coefficients of the
left increments of $Q$ on a sequence of refining grids. Even when
both coefficients are positive, their ratio can force a strict gain.
For $L\le1/3$, averaging the coefficients leads to a translation identity
for $dQ$ that is incompatible with a nonintegral reciprocal.
Sections~\ref{small} and~\ref{mid} use this comparison and a binary
construction. Section~\ref{uniformproof} proves Theorem~\ref{uniform}
by controlling the gain as $p$ tends to zero. Section~\ref{size}
deduces the upper bound in Theorem~\ref{dimension} from an open interval
of improvement. Section~\ref{many} estimates the dimension of a set of
fortunes admitting improvements at every subfair probability.

\section{An exact comparison of left increments}
Henceforth $0<L<1/2$ and $R=q/p$. We restrict stakes to $[0,b(f)]$.
To justify this restriction, simulate an arbitrary strategy on a
second bankroll driven by the same outcomes. Copy its stakes, truncating
each at the amount still needed by the actual bankroll. Until success
the actual bankroll dominates the simulated one. Indeed a win on a
truncated stake ends the game, and a loss on it can only increase the
advantage. Thus every simulated success entails actual success.

The win and loss maps $W(f)=f+b(f)$ and $D(f)=f-b(f)$ are continuous
and nondecreasing. A block of $N=\lceil1/L\rceil+2$ losses guarantees
absorption from $f\le1/2$, and a block of $N$ wins does so from
$f\ge1/2$. With $0$ and $1$ absorbing, the expected fortune at step $n$ therefore
converges uniformly in the initial fortune to
$Q$, with error at most $(1-p^N)^{\lfloor n/N\rfloor}$. In particular
$Q$ is continuous and nondecreasing, with boundary values $0,1$ and
\begin{equation}\label{bold}
 Q(f)=pQ(W(f))+qQ(D(f)).
\end{equation}
We write $\mu=\mu_{L,p}=dQ$ for the resulting
atomless probability measure.

\begin{lemma}\label{fill}
For each nonempty open interval in $(0,1)$, some finite word in $W,D$
maps it onto a set containing $(0,1)$. In particular $\mu$ has full support.
\end{lemma}
\begin{proof}
Use the available successor
\[
 F(f)=\begin{cases}
 2f& f<L,\\
 f-L& L\le f\le 1-L,\\
 2f-1& f>1-L.
 \end{cases}
\]
The sole jump is at $L$. Until an open image contains $L$, each image
is an open interval. Its length at least doubles every $N$ steps, since
a run of slope-one steps subtracts $L$ at each step. This length argument
can be applied to the finitely many affine pieces of each iterate.
Before a crossing, each step on the whole interval is a single choice
of $W$ on the left of $L$ or $D$ on the right. In particular the change
of slope at $1-L$ does not change that choice. Once an image contains
$L$, applying $D$ gives an interval containing $(0,\epsilon)$ for some
$\epsilon>0$. Iterating $W$ now covers $(0,1)$, since $W(0)=0$ and
$W^n(\epsilon)$ reaches $1$ in finite time. For such a word of length $J$,
monotonicity and iteration of \eqref{bold} give mass at least $p^J$
to the original interval.
\end{proof}

\subsection{The coefficient at a grid point}\label{amp}
For the grid arguments, let $L=a/b$ in
lowest terms, $0<2a<b$, and set $h_n=1/(b2^n)$,
$G_n=\{ih_n:1\le i\le b2^n\}$, $\D=\bigcup_{n\ge0}G_n$.

\begin{lemma}\label{limit}
For $x\in\D$ the following limit exists and lies in $[0,1]$:
\[
 c(x)=\lim_{n\to\infty}\frac{Q(x)-Q(x-h_n)}
                              {q^n[1-Q(1-1/b)]}.
\]
It satisfies $c(1)=1$ and
\begin{equation}\label{c}
 c(x)=\begin{cases}
 R^{-1}c(2x)&0<x\le L,\\
 pc(x+L)+qc(x-L)&L<x\le1-L,\\
 c(2x-1)&1-L<x<1.
 \end{cases}
\end{equation}
Moreover $M=c(1-L)\ge p$ is a maximum among interior grid points.
\end{lemma}
\begin{proof}
Write $c_n$ for the normalized quotient. Lemma~\ref{fill} guarantees
that its denominator is positive. For a fixed $G_m$ and $n>m$,
subtract \eqref{bold} at the two ends of each small interval. In the
outer rows of \eqref{c} the right side uses $c_{n-1}$, and in the
middle row it uses $c_n$. At $1$ we have $c_n(1)=1$ by repeated
doubling of the distance to the target, since $1/b\le L$. All the arguments on the
right stay in $G_m$. The branch conventions in \eqref{c} come from
approaching the breakpoints from the left.

To see convergence, regard the middle rows as transitions of probabilities
$p,q$ with no change of index. A lower row goes to $2x$ with probability
$R^{-1}$ and to a cemetery state of value zero otherwise. An upper row
goes to $2x-1$ with certainty. Both outer rows consume one unit of the
index, and $1$ is a terminal success. Middle excursions end almost surely,
since consecutive losses leave the middle in bounded time. On the finite
grid every interior state has a positive-probability path to the cemetery,
by following losses from the middle, doubling the distance from $1$ in
the upper region, and taking the killing option in the lower region. The strict inequality $R>1$
is used here.
Thus termination has a geometric tail in blocks of a fixed finite number
of transitions. Unrolling to index $m$ leaves a bounded remainder from
$c_m$ multiplied by a probability tending to zero. The limit is exactly
the probability of reaching $1$ before killing. The only way to enter $1$
from the interior is from $1-L$, giving the maximum assertion by conditioning at the first visit to $1-L$.
The direct transition from there to $1$ has probability $p$.
\end{proof}

For an interior grid point $x$, we have $c(x)>0$ precisely when bold
play from $x$ can reach $1-L$. Indeed, until then the chain in the
proof has exactly the same possible interior moves as bold play.
The coefficient thus refines the reachability test in \cite{S}.

\begin{prop}\label{comparison}
If no smaller first stake improves on bold play anywhere in $(L,1-L)$,
then for every $x\in\D$ with $0<x\le1-2L$,
\begin{equation}\label{nec}
 c(x+2L)\ge R^2c(x).
\end{equation}
If this fails, $f=x+L-h_n$ and $s=L-h_n$ give \eqref{gain} for all
sufficiently large $n$.
\end{prop}
\begin{proof}
For $h_n<\min(x,L)$ we have $L<f<1-L$ and $0<s<L$. The gain is
\[
 q[Q(x)-Q(x-h_n)]-p[Q(x+2L-h_n)-Q(x+2L-2h_n)].
\]
Divide by $q^n[1-Q(1-1/b)]$ and take limits. Since $2h_n=h_{n-1}$,
the result is $qc(x)-p(q^{-1}-1)c(x+2L)=q[c(x)-R^{-2}c(x+2L)]$.
This calculation accounts for the square in \eqref{nec}.
\end{proof}

\section{Caps at most one third}\label{small}
\begin{lemma}\label{average}
The Ces\`aro means of $\nu_m=q^m\sum_{x\in G_m}c(x)\delta_x$
converge weakly to $\beta\mu$ for some $\beta>0$.
\end{lemma}
\begin{proof}
Define two continuous maps of the unit interval by
\[
 U(z)=\begin{cases}z/2&z\le2L,\\z-L&z>2L,\end{cases}
 \qquad
 V(z)=\begin{cases}z+L&z\le1-2L,\\(1+z)/2&z>1-2L.\end{cases}
\]
For $P\lambda=pU_\#\lambda+qV_\#\lambda$ (pushforwards), the distribution
function of $P\mu$ is the right side of \eqref{bold}. Thus $P\mu=\mu$.
This stationary probability is unique. Couple any two initial laws by
common independent map choices. Both maps are nonexpansive and $U^N$
is $1/2$-Lipschitz since every branch includes a halving. Almost surely
infinitely many disjoint blocks of $N$ successive $U$'s occur, forcing
the distance to zero. Test against continuous functions to get uniqueness.

Write $P=K+J$ for the halving and translation parts respectively,
with ties as displayed. For $m\ge1$,
\begin{equation}\label{transfer}
 \nu_m=K\nu_{m-1}+J\nu_m.
\end{equation}
Indeed at $x\le L$ the halving term gives $pq^{m-1}c(2x)=q^mc(x)$,
and at $1-L<x\le1$ it gives $q^mc(2x-1)$. The two translations
give the middle row of \eqref{c}.

Taking masses in \eqref{transfer} and using $|P\nu_m|=|\nu_m|$ gives $|K\nu_m|=|K\nu_0|=\kappa>0$ since the atom at
$1$ contributes $q$ to $|K\nu_0|$. A sequence of $N$ choices of $U$ cannot
use translations alone, so $\|J^N\|\le1-p^N$ in total variation.
Solving \eqref{transfer} by the geometric series for $J$ bounds the
masses of $\nu_m$ uniformly by $N\kappa/p^N$ for $m\ge1$.
On the compact unit interval the averages thus have weakly convergent
subsequences. Every such limit is stationary by telescoping
$(I-P)\nu_m=K\nu_{m-1}-K\nu_m$ and using continuity of $U,V$.
It has mass at least $\kappa$ and is a multiple of $\mu$. Finally,
$|K\lambda|=p\lambda([0,2L])+q\lambda((1-2L,1])$ passes to this limit
since $\mu$ has no atoms. The multiple is $\kappa/|K\mu|$, independent
of the subsequence.
\end{proof}

\begin{prop}\label{rigid}
For $L\le1/3$, condition \eqref{nec} implies $1/L\in\mathbb Z$.
\end{prop}
\begin{proof}
In the middle row of \eqref{c},
$c(x+L)=pc(x+2L)+qc(x)$ for $0<x\le1-2L$ on the grid.
Thus \eqref{nec} implies both $c(x+L)\ge R c(x)$ and
$c(x+2L)\ge R c(x+L)$. Their ranges cover all $0<x\le1-L$ on the grid,
since $1-2L\ge L$. Translation by $L$ preserves grid alignment, so summation
and Lemma~\ref{average} give
\begin{equation}\label{shift}
 \mu(I+L)\ge R\mu(I),\qquad I\subset(0,1-L)
\end{equation}
for all intervals, by atomlessness. Since $Q(L)=pQ(2L)$ there is
equality for $(0,L)$ and hence by additivity for all its subintervals.
The middle equation gives
\[
 \mu(I+L)-R\mu(I)=\mu(I)-R\mu(I-L)
 \quad (I\subset(L,1-L)).
\]
Hence equality propagates to all of \eqref{shift} by splitting at
multiples of $L$.

The bottom equation $Q(x)=pQ(2x)$ and this equality imply
$\mu(I+L/2)=R\mu(I)$ on $(0,L/2)$. On $(L/2,L)$ they give instead
$\mu(I+L/2)=\mu(I)$, by applying the first rule to $I-L/2$.
Both rules repeat on every translated half-cell where the intervals
fit inside $[0,1]$. But the top equation $Q(x)=p+qQ(2x-1)$ forces
$\mu(I+L/2)=R\mu(I)$ throughout $(1-L,1-L/2)$.
This last interval has length $L/2$. If $1-L$ is not an integral
multiple of $L$, it overlaps some $(jL+L/2,(j+1)L)$ in an open interval.
That contradicts full support and $R>1$.
\end{proof}

\section{Caps above one third}\label{mid}
Set $r=1-2L$, so $0<r<L$. We use parity, a finite table of inequalities and a binary construction.

\subsection{Even denominators}
For $1/3<L<1/2$, the case of even $b$ falls under
\cite[Theorem~1]{C}, since $b\bmod a=b-2a$. We give explicit points for
the comparison, independent of $p$, to use again in Section~\ref{uniformproof}.
Suppose $b$ is even. Work in integer units and put
$m=b-2a$, $u=b-a$ and $C(z)=c(z/b)$. Then $m$ is even, $a,u$ are
odd and $0<m<a$. Among interior integer points only $u$ has a positive
coefficient. Indeed, each outer step produces an even integer. A middle
point other than $u$ has two strictly outer successors, producing even
integers on the next step. Thus from any interior integer other than $u$
one cannot reach $u$, and the assertion follows from Lemma~\ref{limit}.

Choose the least $k$ with $2^k m>u$ and put $z=u/2^k$.
Then $0<z<m$ and $C(z)=R^{-k}M$ since $u/2<a$. For $z+2a$ the
initial distance to the target is $m-u/2^k$.
The first $k$ steps are upper steps because
$2^{k-1}m-u/2\le u/2<a$. They give the interior index $b+u-2^km$.
If $2^km\ne b$, this index is different from $u$, giving
$C(z+2a)=0$ and contradicting \eqref{nec}.

If $2^km=b$, then $m=\gcd(m,b)=2$, $b=2^{k+1}$ and $a=2^k-1$
with $k\ge2$. Set $e=2^{1-k}$ and replace $z$ by $(a+e)/2^{k-1}<2$.
After $k-1$ bottom steps $z$ reaches $a+e$. Its win successor $2a+e$
has distance $2-e=a/2^{k-1}$ from the target, so reaches $u$ by upper
steps. Hence $C(z)>0$. Meanwhile the distance of $z+2a$ after $k-1$
upper steps is $1-e$. A further $k-1$ upper steps give distance
$2^{k-1}-1$, a positive integer strictly below $a$. The resulting
coefficient is zero. This again violates \eqref{nec}.

\subsection{A finite cover by affine inequalities}
Scale by $L$ and measure distance from the target. Put
\[
 t=r/L=1/L-2,\quad T=2+t,\quad A(v)=c(1-Lv)/M\quad (0<v<T)
\]
at grid arguments. Thus $A\le1$ and $A(1)=1$. Substituting the outer
rows into the middle row of \eqref{c} gives
\begin{equation}\label{dist}
 A(v)=\begin{cases}
 A(2v)& 0<v<1,\\
 p[A(2v-2)+A(2v-t)]&1<v<1+t,\\
 R^{-1}A(2v-T)&1+t\le v<T.
 \end{cases}
\end{equation}
Both middle successors before substitution are strictly outer, since $t<1$.
In particular $A(v)<1$ for every $v>1$, since $2p<1$.
A second useful bound is
\begin{equation}\label{strong}
 1<v<1+t,\quad 4v>3+3t \quad\Longrightarrow\quad A(v)<R^{-1}.
\end{equation}
Indeed $2v-t>1+t$ and $4v-2-3t>1$, so $A(2v-t)<R^{-1}$ and
$p(1+R^{-1})=R^{-1}$.

Choose integers $k\ge2$, $i\ge0$ such that
\[
 t\le 2^{-i},\qquad z=(T-2^{-i})/2^k<t.
\]
Starting at $x=Lz$, the first $k$ bottom steps double the fortune,
since $2^{k-1}z\le1$. The resulting distance $2^{-i}$ in scaled
units then doubles to $1$ by upper steps. Thus $c(x)=M R^{-k}$.
The comparison point $x+2L$ has scaled distance $v=t-z$.
To contradict \eqref{nec}, it suffices to verify
\begin{equation}\label{goal}
 A(v)<R^{-(k-2)}.
\end{equation}

Table~\ref{cert} proves \eqref{goal} for $1/7\le t<1$, equivalently
$1/15\le r<1/3$, except for two dyadic caps already settled. Each word
is read left to right. Start at $v=t-z$ and apply the following rules.
\begin{center}
\small
\begin{tabular}{clll}
\toprule
Letter & Required inequality & Action & Power counted\\
\midrule
\texttt{H}&$0<v<1$&$v\gets 2v$&0\\
\texttt{B}&$1+t\le v<T$&$v\gets 2v-T$&1\\
\texttt{X}&$1<v<T$&finish by $A(v)<1$&0\\
\texttt{C}&$1<v<1+t,\ 4v>3+3t$&finish by \eqref{strong}&1\\
\bottomrule
\end{tabular}
\end{center}
Every word ends with a strict bound, and its counted powers sum to $k-2$.
All tests are affine in $t$. Strict positivity on an open interval
means nonnegative values at both endpoints with at least one positive.
For $t=l$ test the stated inequalities directly. This verifies the
whole cover by rational arithmetic.

\begingroup
\setlength{\intextsep}{8pt}
\setlength{\abovecaptionskip}{4pt}
\setlength{\belowcaptionskip}{5pt}
\begin{table}[!ht]
\small
\centering
\caption{Proof of \eqref{goal}. Use the middle columns for $l<t<h$
and the last two for $t=l$. The two omitted points give $L=7/16,3/8$.}
\label{cert}
\setlength{\tabcolsep}{9pt}
\renewcommand{\arraystretch}{1.06}
\begin{tabular}{@{}rrclcl@{}}
\toprule
\multicolumn{2}{c}{Range} & \multicolumn{2}{c}{Open interval}
& \multicolumn{2}{c}{Left endpoint}\\
\cmidrule(lr){1-2}\cmidrule(lr){3-4}\cmidrule(lr){5-6}
$l$ & $h$ & $k,i$ & Word & $k,i$ & Word\\
\midrule
$1/7$ & $17/118$ & $4,1$ & \texttt{HHHHHBHHBX} & $4,0$ & \texttt{HHHHBHHHBHHHX} \\
$17/118$ & $17/117$ & $4,1$ & \texttt{HHHHHBHC} & $3,0$ & \texttt{HHHHHHHHHHC} \\
$17/117$ & $17/116$ & $4,0$ & \texttt{HHHHBHHHBX} & $3,0$ & \texttt{HHHHHHHHHC} \\
$17/116$ & $17/115$ & $4,0$ & \texttt{HHHHBHHC} & $3,0$ & \texttt{HHHHHHHHHBX} \\
$17/115$ & $3/20$ & $4,2$ & \texttt{HHHHHHBBX} & $3,0$ & \texttt{HHHHHHHHC} \\
$3/20$ & $9/59$ & $4,1$ & \texttt{HHHHHBHBX} & $3,0$ & \texttt{HHHHHHHHBX} \\
$9/59$ & $9/58$ & $4,0$ & \texttt{HHHHBHHBX} & $3,0$ & \texttt{HHHHHHHC} \\
$9/58$ & $3/19$ & $4,0$ & \texttt{HHHHBHC} & $3,0$ & \texttt{HHHHHHHBHX} \\
$3/19$ & $9/56$ & $3,0$ & \texttt{HHHHHHHBX} & $3,0$ & \texttt{HHHHHHHBX} \\
$9/56$ & $9/55$ & $3,0$ & \texttt{HHHHHHC} & $4,0$ & \texttt{HHHHBHBHHX} \\
$9/55$ & $1/6$ & $4,1$ & \texttt{HHHHHBBX} & $3,0$ & \texttt{HHHHHHBHHHX} \\
$1/6$ & $5/29$ & $4,0$ & \texttt{HHHHBHBX} & $4,0$ & \texttt{HHHHBHBX} \\
$5/29$ & $5/28$ & $3,0$ & \texttt{HHHHHHBX} & $3,0$ & \texttt{HHHHHHBX} \\
$5/28$ & $5/27$ & $3,0$ & \texttt{HHHHHC} & $4,0$ & \texttt{HHHHBBHHHX} \\
$5/27$ & $11/57$ & $4,0$ & \texttt{HHHHBBHX} & $3,0$ & \texttt{HHHHHBHHHX} \\
$11/57$ & $1/5$ & $3,0$ & \texttt{HHHHHBHX} & $3,0$ & \texttt{HHHHHBHX} \\
$1/5$ & $3/14$ & $3,0$ & \texttt{HHHHHBX} & $4,2$ & \texttt{HHHHBHHBHHHX} \\
$3/14$ & $3/13$ & $3,0$ & \texttt{HHHHC} & $4,1$ & \texttt{HHHHBBHHHX} \\
$3/13$ & $7/30$ & $4,1$ & \texttt{HHHHBBX} & $3,0$ & \texttt{HHHHBHHHX} \\
$7/30$ & $13/54$ & $3,0$ & \texttt{HHHHBHHX} & $3,0$ & \texttt{HHHHBHHX} \\
$13/54$ & $7/27$ & $3,0$ & \texttt{HHHHBHX} & $3,1$ & \texttt{HHHHHHBHX} \\
$7/27$ & $2/7$ & $3,0$ & \texttt{HHHHBX} & $3,1$ & \texttt{HHHHHBHHX} \\
$2/7$ & $1/3$ & $3,0$ & \texttt{HHHC} & \multicolumn{2}{c}{dyadic} \\
$1/3$ & $5/14$ & $3,1$ & \texttt{HHHHBX} & $3,0$ & \texttt{HHHBHHX} \\
$5/14$ & $5/13$ & $3,0$ & \texttt{HHHBHX} & $2,0$ & \texttt{HHHHHHX} \\
$5/13$ & $3/7$ & $3,0$ & \texttt{HHHBX} & $2,0$ & \texttt{HHHHHX} \\
$3/7$ & $1/2$ & $2,0$ & \texttt{HHHHX} & $2,0$ & \texttt{HHHHX} \\
$1/2$ & $2/3$ & $2,0$ & \texttt{HHHX} & $3,0$ & \texttt{HHC} \\
$2/3$ & $1$ & $2,0$ & \texttt{HHX} & \multicolumn{2}{c}{dyadic} \\
\bottomrule
\end{tabular}

\medskip
\begin{minipage}{\textwidth}
\small
For example, at $t=1/2$ ($L=2/5$), $k=3$ and $i=0$ give $z=3/16$
and $v=5/16$. Two \texttt{H} steps give $5/4$, which satisfies
$1<5/4<3/2$ and $5>9/2$. Thus \texttt{HHC} gives
$c(3/40+2L)<M/R=R^2c(3/40)$.
The resulting fortunes are $19/40-h_n$ with stakes $2/5-h_n$.
\end{minipage}
\end{table}
\endgroup

\subsection{A binary construction near one half}\label{binarysec}

We now allow real $L$. A direct construction gives one starting
fortune and a whole interval of stakes, all independent of $p$.

\begin{prop}\label{binary}
Suppose $r=1-2L$ is nondyadic and $0<r<1/15$. There exist $0<x<r$
and $0<h_0<L$ such that at fortune $L+x$, the stake $L-h$ followed
by bold play gives a strict improvement for \emph{every} $0<h<h_0$
and $0<p<1/2$. For each fixed $p$,
\[
 \lim_{h\downarrow0}\frac{\mu([x,x+h])}{\mu([x+2L-h,x+2L])}=+\infty.
\]
If $L$ is rational then $x$ can be chosen rational.
\end{prop}

\begin{proof}
Write $r=0.d_1d_2\ldots$ in binary and let $j$ be the first index with
$d_j=1$. We construct binary numbers $x=0.x_1x_2\ldots$ and
$y=0.y_1y_2\ldots$ satisfying
\begin{equation}\label{eq:binarycarry}
 x_t-y_t=d_t+c_{t+1}-2c_t,\qquad c_t\in\{0,1\},\qquad c_1=1.
\end{equation}
Summing with weights $2^{-t}$ then gives $y=x+2L$.
We require runs of identical digits in each sequence from position $j$
onward to have length at most three, and we require
\[
 D_m=\sum_{t=1}^m(x_t-y_t)\longrightarrow+\infty.
\]

Process the digits from right to left. Encode the two bits $(x_t,1-y_t)$
by signs, with $+$ representing one. If $d_t=c_{t+1}$ we can choose either
mixed pair of signs and must set $c_t=d_t$. Otherwise we can choose
$++$ with $c_t=0$ or $--$ with $c_t=1$.
For the suffix already constructed, let $a,b$ be its two initial run
lengths with their signs attached. Throughout the construction for $t>j$
we maintain
\[
 1\le |a|,|b|\le3,\qquad \min(|a|,|b|)\le2,\qquad
 a,b<0\ \Longrightarrow\ \min(|a|,|b|)=1.
\]
Use the potential
\[
 \Phi(a,b)=
 \begin{cases}
  2 & \max(a,b)=3\text{ or }a=b=2,\\
  1 & \text{otherwise, if }\max(a,b)=2\text{ or }a=b=1,\\
  0 & \text{otherwise}.
 \end{cases}
\]
When a mixed pair is required, reverse both signs if they differ.
If they agree, reverse the sign on the longer run and extend the shorter
one, breaking ties arbitrarily. This preserves the conditions and never
increases $\Phi$. In fact, reversing both signs gives two opposite runs of
length one. For two negative runs the extended run reaches length two,
and for two positive runs the extended run reaches length two or three,
the latter only if $\Phi$ was already two.

When the choice is between $++$ and $--$, choose $++$ if $\Phi<2$ and $--$
if $\Phi=2$. In the first case neither positive run has length three and
at most one has length two. The conditions persist and $\Phi$ increases
by at most one. In the second case there is a positive run, and any
negative run has length at most two. The result has two negative runs
with at least one of length one, and $\Phi$ resets to zero.
Hence in any block of indices greater than $j$ containing $P_+$ pairs
$++$ and $P_-$ pairs $--$, the total change in $\Phi$ is at least $-2$
and at most $P_+-2P_-$. It follows that
\[
 P_+-P_-\ge (P_++P_--4)/3.
\]

These rules define an infinite construction by compactness. Start just
beyond any finite truncation with $a=b=1$ and carry zero, then pass to
a subsequence on which all digits, carries and states stabilize at each
fixed position. The bounded run lengths ensure the limiting states are
the actual signed run lengths. There must be infinitely many choices
between $++$ and $--$, since otherwise $d_t=c_{t+1}=c_t$ eventually,
contrary to the assumption on $r$. The count inequality gives $D_m\to+\infty$
regardless of the finite prefix.

At $t=j$ impose $c_j=1$. If $c_{j+1}=1$ use the mixed rule.
If $c_{j+1}=0$ put $--$. This is possible because the pair at $j+1$
was either $++$ or mixed, and the mixed rule leaves every negative
run of length at most two. Thus the run bound holds from $j$ onwards.
For all $t<j$ use $--$ and $c_t=1$, completing \eqref{eq:binarycarry}.
Both $x$ and $y$ lie strictly between zero and one, hence $0<x<r$.

Let $T(z)=2z\bmod 1$. Every binary suffix from position $j$ onwards lies
in $[1/15,14/15]$, by comparison with the repeating words $0001$ and
$1110$. If the next suffix lies in that interval, the current value has
distance at least $(1/15-r)/2$ from $[L,1-L]$, as is seen by prepending
either bit. For $t<j$ the bit of $x$ is zero and the bit of $y$ is one.
Prepending a zero to a value at most $14/15$ or a one to a value
at least $1/15$ keeps it outside the middle with the same margin.
Further such digits move the values toward zero and one respectively. Thus both forward orbits stay a positive distance from
$\{0,1\}\cup[L,1-L]$, including the finitely many initial positions.

\smallskip\noindent\emph{A bound uniform in the probability.}
Choose $\eta>0$ smaller than this distance. For $0<h<\eta/2$ choose
$m$ so that $\eta/2\le 2^m h<\eta$. On each of the first $m$ iterates,
the indicated intervals stay on the same outer branches as their respective
endpoints. Iterating the bold equations yields
\[
 \frac{\mu([x,x+h])}{\mu([y-h,y])}
 =R^{D_m}\,
 \frac{\mu([T^m x,T^m x+2^m h])}{\mu([T^m y-2^m h,T^m y])}.
\]
Write $A,B$ for the two terminal masses in the second factor. The key
point is that there is a constant $C=C(L,\eta)$ independent of $m,h,p$
such that
\begin{equation}\label{ratio}
 R^{-C}\le A/B\le R^C.
\end{equation}
Indeed, partition $[0,1]$ into finitely many equal cells of mesh less
than $\eta/6$. Each terminal interval contains a cell. By Lemma~\ref{fill}
there is a common integer $J$ such that $A,B\ge p^J$ for all $p$.
For $p\le1/4$ use $p\ge R^{-2}$ and $A,B\le1$.

For $1/4\le p<1/2$, let $X_i$ be the bold fortune and $\tau$ the
absorption time. The block estimate in Section~2 gives
$\mathbb E_z\tau\le N4^N$. Summing the expected losses up to absorption
(first stop at $\tau\wedge n$ and pass to the limit) gives
\[
 0\le z-Q(z)=(1-2p)\mathbb E_z\sum_{i<\tau}b(X_i)
 \le LN4^N(1-2p).
\]
Thus each mass differs from the common interval length by at most
$LN4^N(1-2p)$. Since both masses are at least $4^{-J}$,
\[
 |\log A-\log B|\le 2LN4^{N+J}(1-2p)
 \le LN4^{N+J}\log R.
\]
Here $\log((1+u)/(1-u))\ge2u$ for $0\le u<1$. This proves
\eqref{ratio} with $C=\max(2J,LN4^{N+J})$.

It follows that the original ratio is at least $R^{D_m-C}$. This
tends to infinity for each fixed $p$, and exceeds one for all subfair
$p$ once $D_m>C$. The gain at $L+x$ is
\begin{equation}\label{firstgain}
 q\mu([x,x+h])-p\mu([y-h,y]).
\end{equation}
It is therefore positive for all $0<h<h_0$ with a common $h_0$.
This argument uses only separation of the two orbits from the endpoints
and middle interval, $y=x+2L$, and $D_m\to+\infty$.

\smallskip\noindent\emph{Rational witnesses and a rate.}
For rational nondyadic $r$ in this range, the point $x$ can be taken
rational, with an explicit algorithm. Suppose the digits of $r$ strictly
after position $s\ge j$ repeat in blocks of length $d$. Fix a deterministic
tie rule. Processing one block from right to left maps the finite state
$(a,b,c)$ at its right boundary to the state at its left boundary.
Starting at $(1,1,0)$, iterate the block map until a state repeats.
There are at most $6^2\cdot 2=72$ states. If the resulting cycle has
length $e$, take $e$ consecutive blocks with the same cycle state at
both ends and repeat this output indefinitely to the right of position
$s$. The matching states ensure the local rules at each join. As in the
compactness argument, bounded runs ensure the recorded lengths agree
with the actual suffixes. Process positions $s$ down to $1$ by the rules
above. The denominators of $x$ and $y$ then divide $2^s(2^{ed}-1)$.

On this cycle at least one step has equal signs, since a cycle of mixed
pairs would make the input digits constant. The count estimate over
arbitrarily many repetitions therefore gives a strictly positive mean
$\gamma$ of $x_t-y_t$ on the cycle. Thus $D_m=\gamma m+O(1)$.
Since $m=\log_2(1/h)+O_L(1)$, \eqref{ratio} gives, for this fixed
construction,
\[
 \log_R\frac{\mu([x,x+h])}{\mu([y-h,y])}
  =\gamma\log_2(1/h)+O_L(1),
\]
uniformly over $0<p<1/2$.
\end{proof}
\begin{proof}[Conclusion of the proof of Theorem~\ref{main}]
For rational $0<L<1/2$ with nonintegral reciprocal,
Proposition~\ref{rigid}, the even denominator argument and
Table~\ref{cert} produce violations of \eqref{nec} in their respective ranges. Proposition~\ref{comparison}
then supplies rational improving pairs. Any rational cap still untreated has $0<r<1/15$ and odd denominator,
so $r$ is nondyadic. Proposition~\ref{binary} then permits any
sufficiently small rational stake reduction. Combining these conclusions
with \cite{DS,W,S} proves the classification.
\end{proof}

\subsection{Proof of Theorem~\ref{uniform}}\label{uniformproof}
Fix a rational $1/3<L<1/2$ and $0<p_0<1/2$. We will choose one
starting fortune and first stake that work for the entire interval
$0<p\le p_0$. The argument must control the gain all the way down to zero.
\begin{proof}
In the binary case take the rational $x$ of Proposition~\ref{binary}
and a rational $0<h<\min(h_0,\delta)$. The pair $f=L+x$, $s=L-h$
works on the entire subfair range.

For the other two constructions we found an $x$ independent of $p$
such that $c(x)-R^{-2}c(x+2L)>0$ throughout $(0,1/2)$.
On a fixed grid $G_m$ containing these two points the convergence in
Lemma~\ref{limit} is uniform for $0\le p\le p_0$, with $R^{-1}=p/q$
extended to zero. At $p=0$ the bold equations on this grid have solution
$Q(z)=\mathbf 1_{\{1\}}(z)$, since successive losses lead to zero
from every grid point below one.
The denominator $1-Q(1-1/b)$ is at least $q^J$ for some $J$ by
consecutive losses from that fixed interior point. Thus $c_m$ is uniformly bounded, as $q\ge1-p_0$. Resolving the middle excursions
gives an iteration on the interior states
\[
 c_n=B(p)c_{n-1}+d(p),\qquad n>m.
\]
Here $B$ is substochastic, with row sums at most one, and $d$ records
absorption at $1$. Their entries are rational functions regular at zero, by
finite linear elimination (at zero the middle steps move strictly
downward). The geometric termination estimate is uniform because the
specified paths to killing have probabilities bounded below on this
compact range. In particular the powers of $B$ tend uniformly to zero on $[0,p_0]$.
At $p=0$ the matrix $B(0)$ is nilpotent, since upper
and middle moves decrease the state and a bottom move kills.
Thus $c=(I-B)^{-1}d$ is regular at zero, and for some integer $j$
we have $\|B(p)^j\|=O(p)$ there.

The limiting normalized gain of Proposition~\ref{comparison} is a
positive rational function, hence at least $C p^d$ near zero for
some $C>0$ and finite integer $d\ge0$. Since
$c_n-c=B^{n-m}(c_m-c)$, the error in the normalized gain, which uses
levels $n$ and $n-1$, is $O(p^{d+1})$ uniformly for all sufficiently
large $n$. Indeed one can take $d+1$ blocks of length $j$ and use the
substochastic bound for all remaining powers. This proves strict
positivity near zero. On the remaining compact interval it follows
from uniform convergence and the positive minimum of the limit.
Take such an $n$ with $h_n<\min(\delta,x,L)$ and use the pair from
Proposition~\ref{comparison}.
\end{proof}

\section{How often can bold play be optimal?}\label{size}
Fix $p$ and any real nonreciprocal cap $L<1/2$.
There is a strict one-step gain somewhere, by the following elementary
form of the optimality principle used in \cite[p.~556]{HPS}. Indeed, if no such gain
existed, \eqref{bold} and the inequalities for every stake would
make $Q$ of the fortune a bounded supermartingale under every strategy.
Its initial value would bound the probability of success by each
finite time, contradicting Theorem~\ref{main}. Continuity, using
$\min(s,b(f))$ near a strict pair, gives an open interval $O$ of
strict improvement. Shrinking $O$ if needed, the same stake works
throughout $O$, since a strict gain requires $0<s<b(f)$.

Following the propagation argument of \cite[p.~559]{HPS}, let $A_*$
consist of points from which no finite word in $W,D$,
including the empty word, reaches $O$. This set is closed and forward
invariant under both maps. By Lemma~\ref{fill} it has empty interior.
From every point outside $A_*$ one can follow bold play until the
first visit to $O$, make one improving wager, and resume bold play.
A visit occurs with positive probability. Conditioning on its time and fortune
gives a strict improvement. Thus $\B\subset A_*$. In particular the construction needs at most
one departure from bold play on each path, even if some paths never
reach $O$.

\subsection{Upper box dimension for real caps}
Put $G=F^{2N}$ with $F$ as in Lemma~\ref{fill}. Off finitely many
partition points, $G$ has $m$ open affine branches of slope at least
four. Fix $\delta>0$ smaller than the shortest branch length.
Every interval of length at least $\delta$ contains a closed gap of
some common length $\eta>0$ disjoint from $A_*$. Indeed, take a finite
grid of mesh below $\delta/3$ and a gap in the interior of each cell.

Begin with $(0,1)$ and record its endpoints separately. At level $n$
each retained open interval $J$ has $G^n$ affine on it, of slope $d_J$,
with image $I_J$. For $|I_J|\ge\delta$ delete one such gap from the
image and pull the deletion back to $J$. Split remaining images at
branch boundaries for $G$, pull back these cuts and record cut points
as singletons. Forward invariance ensures that no point of $A_*$ is
lost. A short image meets at most one cut and gives at most two children.
A long image, after one deletion, gives at most
$C_0=m+2$. Define
\[
 M_n=\sum_J |J|,\qquad S_n=\sum_J d_J^{-1},\qquad
 P_n=\sum_{|I_J|\ge\delta} d_J^{-1}.
\]
We have $M_n\le S_n$ since $|J|=|I_J|/d_J$. Each child contributes
at most $1/(4d_J)$ to $S_{n+1}$, and each long image costs its parent
$\eta/d_J$ in length. Hence
\[
 M_{n+1}\le M_n-\eta P_n,\qquad
 S_{n+1}\le S_n/2+C_0P_n.
\]
With $\alpha=\eta/(2C_0)$ and $\rho=1-\alpha/(2(1+\alpha))$ we obtain
\[
 M_{n+1}+\alpha S_{n+1}\le M_n+\alpha S_n/2
 \le \rho(M_n+\alpha S_n).
\]
Thus the total length is $O(\rho^n)$, and all intervals and recorded
singletons through stage $n$ number $O(C_0^n)$. The covering number
at scale $\epsilon$ is $O(C_0^n+\rho^n/\epsilon)$. Taking
$n=\lfloor\log(1/\epsilon)/\log(C_0/\rho)\rfloor$ gives
\[
 \overline{\dim}_{\rm B}\B\le\overline{\dim}_{\rm B} A_*
 \le\frac{\log C_0}{\log(C_0/\rho)}<1.
\]

\subsection{Uniform porosity for rational caps}
For $L=a/b$, each of the $b$ open cells of length $1/b$ contains
a gap missing $A_*$ of a common length $g>0$. In any interval of
length $\ell\le1/b$ choose a full open cell of the grid of mesh $h_n$
with $\ell/4<h_n\le\ell/2$. Each iterate of $F$ maps that cell affinely
onto a cell of the same or next coarser grid until it reaches mesh $1/b$.
Indeed the cuts are grid points, translations preserve the grid and
doubling selects the coarser grid. A slope-two step occurs at least once
every $N$ steps. Pulling back a coarse gap leaves a gap of length
at least $bg\ell/4$ in the original interval. This proves uniform porosity.

\subsection{A lower bound near one half}
Write $r=1-2L$. Let $K_L$ be the set of points whose forward orbit under
$T(z)=2z\bmod 1$, including time zero, avoids $(L,1-L)$. For uncapped
bold play the sole nonabsorbing successor is $T(z)$ whenever $z\ne1/2$
is interior. Hence on $K_L$ uncapped bold play is feasible at every
step, so $K_L\subset\B$ by \cite[Ch.~5]{DS}. See \cite{GS} for the
doubling map with an interval removed.

In fact the small-hole theorem of Ferguson and Pollicott
\cite[Theorem~1.2]{FP} gives
\begin{equation}\label{survivor}
  1-\dim_{\mathrm H}\B\ \le\ 1-\dim_{\mathrm H}K_L
  =\frac{r}{\log 2}+o(r)\qquad (r\downarrow0).
\end{equation}
To apply it, identify the unit interval modulo its endpoints with the
circle and use the expanding map $z\mapsto z^2$. The hole is a ball
centered at $-1$, a nonperiodic point since it maps to $1$. The repeller
has dimension one and the derivative has constant modulus two. The
equilibrium measure for the constant potential $-\log 2$ is normalized
arc length (the fair Bernoulli measure in binary coordinates). It gives
the ball mass $r$, and the Lyapunov exponent is $\log 2$. The nonperiodic
factor in the theorem is one. Identifying the endpoints does not affect
dimension. This proves the uniform limit in Theorem~\ref{dimension}.
A direct proof with a weaker constant follows in Section~\ref{many}.

\section{Fortunes that work for all subfair probabilities}\label{many}
Let $E_L$ consist of $f\in(L,1-L)$ for which there is $h_0\in(0,L)$
such that every stake $L-h$ with $0<h<h_0$, followed by bold play,
improves strictly on bold play for every $0<p<1/2$.

\begin{prop}\label{blocks}
For $n\ge7$ put $M_n=\lfloor 2^{n-2}/(n+1)\rfloor-2$.
If $0<r=1-2L<1/(2^{2n-1}-1)$ is nondyadic, then
\[
 \dim_{\mathrm H} E_L\ge\frac{\log_2 M_n}{n}.
\]
Moreover, as $r\downarrow0$ through nondyadic values,
$\dim_{\mathrm H} E_L\ge1-O(r)$.
\end{prop}
\begin{proof}
Partition the digits of $r$ after its first one at $j$ into blocks of $n$
bits. Process a block of value $D$ from right to left, given the incoming
carry $c\in\{0,1\}$. Choose an $n$-bit integer $B$ for the block of $y$,
and set
\[
 A=(B+D+c)\bmod 2^n,\qquad
 c'=\lfloor(B+D+c)/2^n\rfloor.
\]
These are the corresponding block of $x$ and the outgoing carry, as in
\eqref{eq:binarycarry}. Write $g(B)$ for the number of ones in $A$ minus
the number in $B$. When $h=(D+c)\bmod 2^n$ is nonzero, at least
$2^{n-1}/(n+1)$ choices give $g(B)>0$. Indeed, take $i$ to be the index
of the lowest set bit of $h$, starting at zero. Pair each $B$ having
bit $i$ zero with $B+2^i$. Bit $i$ of $A$ was one, so the number of ones
in $A$ cannot increase, even with wraparound. Hence $g$ decreases strictly
within each pair and has at least $2^{n-1}$ nonzero entries. Its sum
is zero by permutation, so it has at most $n$ times as many negative
as positive entries. When $h=0$, all choices have $g=0$.

Discard constant blocks in either coordinate, losing at most four choices.
For each incoming carry, some outgoing carry leaves at least $M_n$
choices. Fix a consistent infinite sequence of carries by the same
finite-truncation and subsequence argument as above. The block choices
are now independent. Impose $c_j=1$, using $--$ at position $j$ if $c_{j+1}=0$
and either mixed pair otherwise. Prepend $--$ at earlier positions.
From $j$ onwards all runs have length at most $2n-2$, since every block
is nonconstant. There are infinitely many blocks with $h\ne0$, since
otherwise $D+c$ would eventually equal $0$ or $2^n$ in each block,
preserving the carry and forcing an eventually constant tail.
The sum $D_m$ is bounded below by the number of completed blocks
with nonzero shift minus $j+n$, allowing for the prefix and a partial
block. Thus $D_m\to+\infty$.
The preceding mass comparison applies with $1/(2^{2n-1}-1)$ in place of
$1/15$, giving $L+x\in E_L$. Taking $M_n$ equiprobable choices in each
block gives mass at most $M_n^{-k}$ on any binary cylinder of $x$
of length $j+kn$ digits, because the corresponding $A$'s are distinct.
An interval of length between $2^{-j-(k+1)n}$ and $2^{-j-kn}$
meets at most two such cylinders up to endpoints, which have zero mass.
The measure of any interval is therefore at most a constant times its
length raised to $\log_2 M_n/n$. Summing over covers proves the first
dimension bound. In fact one $h_0$ suffices throughout this construction
for fixed $L,n$. The run bound and fixed prefix length give common orbit
separation, and the lower bound on $D_m$ is independent of the choices.
\par\smallskip\noindent\emph{A constant fraction of the choices.}
For the linear estimate we use a finite digit-sum bound. Related
questions include the density of nondecreases under addition of a fixed
integer \cite{Ch,DKS} and Hamming weight threshold crossings for shifts
with many runs \cite[Theorem~1.2 and \S3.2]{K}. Here we need a strict
increase modulo $2^n$ for an arbitrary nonzero shift.

Fix a nonzero shift $h$ modulo $2^n$ and let $B$ be uniform over the
$n$-bit integers. In the addition of $h$ to $B$, proceed from least to
most significant bit, discarding the final carry. Call a position active
if its bit of $h$ disagrees with the carry into it. Conditional on earlier
positions, the change in the bit is zero at an inactive position and
uniform on $\{-1,1\}$ at an active one. At an inactive position the carry
out equals the bit of $h$, and at an active position it equals the bit of
$B$. Let $K$ count runs in the bits of $h$ starting with its first one,
including leading zeros of the fixed-width representation encountered
later. The first one is active, and every change of bit in $h$ has an
active position on at least one side. These $K$ requirements each involve an active position, and each
position accounts for at most two. There are therefore at least
$\lceil K/2\rceil$ active positions. In each run the probability of activity at its
$j$th position is at most $2^{1-j}$, since inactivity persists to the
end of that run.

Let $Z_i$ be the sum of bit changes through $i$ positions, $Z_0=0$,
$Z_n=g(B)$, and $I_i$ the indicator of activity at position $i$.
Then $(Z_i)$ is a martingale for the filtration of exposed bits, with
\[
 \mathbb E Z_n^2=\sum_i\mathbb E I_i\le2K.
\]
Stop at the $u$th active position, $u=\lceil K/2\rceil$. Its time
$\sigma$ is at most $n$. Whether each bit is active is known before
that bit is read, so the first $u$ active increments are independent
fair signs. Hence $\mathbb E Z_\sigma^2=u$ and
$\mathbb E Z_\sigma^4=3u^2-2u$. Conditional Jensen at $\sigma$ and
H\"older's inequality give
\[
 \mathbb E|Z_n|\ge\mathbb E|Z_\sigma|
 \ge\frac{(\mathbb E Z_\sigma^2)^{3/2}}{(\mathbb E Z_\sigma^4)^{1/2}}
 \ge\sqrt{u/3}.
\]
Since $\mathbb E Z_n^+=\mathbb E|Z_n|/2$, Cauchy--Schwarz yields
\[
 \mathbb P(Z_n>0)\ge\frac{(\mathbb E|Z_n|)^2}{4\mathbb E Z_n^2}
 \ge\frac{1}{48}.
\]

Now take $n=2^k$, $k\ge12$, with $r<1/(2^{k+10}-1)$.
Discard a pair if either block contains a constant run of length
$k+10$, or has a constant prefix or suffix of length
$s=\lfloor(k+11)/2\rfloor$. Each coordinate is uniform. By the union
bound the excluded fraction is at most $4n2^{-k-10}+8\cdot2^{-s}
\le1/128$. Thus for one outgoing carry we retain a fraction at least
$(1/48-1/128)/2>2^{-8}$, also when $h=0$ and we accept zero change.
Runs across block boundaries have length at most $2s-2\le k+9$.
The construction above, with suffix bound $1/(2^{k+10}-1)$, gives
dimension at least $1-8/2^k$. Taking the largest admissible $k$
gives $2^{-k}\le2^{11}r$, proving the linear estimate.
\end{proof}

\paragraph{Comparison.}
Here is a direct proof that $\dim_{\mathrm H}K_L\ge1-O(r)$, including
dyadic $r$. Use the same run restrictions on a single
coordinate in the last block construction, with no carries or digit
comparison. At least half of all blocks remain, so their concatenations
have dimension at least $1-1/2^k$ and avoid the middle interval under
doubling. Thus along nondyadic $r\downarrow0$ two disjoint sets both have dimension tending to one.
One consists of optimal fortunes and the other of fortunes admitting
strict first-stake improvements for every subfair probability.

\section{Exact examples}\label{examples}
At $p=1/3$ the following rational choices give strict improvements.
The last column is a certified lower bound for the gain in success probability.
\begin{center}
\begin{tabular}{@{}rrrrr@{}}
\toprule
Cap & Fortune & First stake & $n$ & Gain at least\\
\midrule
$2/7$ & $13/28$ & $1/4$ & $16$ & $31264/14348907$\\
$4/15$ & $29/60$ & $1/4$ & $16$ & $4768/4782969$\\
$3/8$ & $303/512$ & $191/512$ & $20$ & $2032/387420489$\\
$7/16$ & $4511/8192$ & $3583/8192$ & $24$ & $121424/10460353203$\\
$2/5$ & $303/640$ & $51/128$ & $16$ & $6272/129140163$\\
$5/11$ & $2821/5632$ & $2559/5632$ & $20$ & $1744/10460353203$\\
\bottomrule
\end{tabular}
\end{center}
The column $n$ counts bold rounds after the first wager. Bound $Q$
from below by the probability of reaching $1$ within $n$ rounds and
from above by the probability of avoiding $0$ through round $n$.
Use the lower bound for both continuations of the modified bet and
the upper bound for both continuations of the bold bet. Multiplication
by $3^{n+1}$ makes every calculation integral.

\paragraph{An exact gain for the 1972 example.}
The pair at $L=2/5$ comes from \cite[p.~560]{HPS}. We give a short
derivation of the expression in \cite[p.~1037, Table~1]{C}, with the
sign chosen to give the gain over bold play.
\begin{equation}\label{hpsgain}
 pQ(f+s)+qQ(f-s)-Q(f)=\frac{p^5q^7(q-p)}{1-p^2q^2}.
\end{equation}
To see this, put $d_i=\mu([(i-1)/5,i/5])$ for $1\le i\le5$ and
$\Delta_j=\mu([j/640,(j+1)/640])$. The gain is $q\Delta_{47}-p\Delta_{558}$.
Apply \eqref{bold} to each interval, doubling its length on outer
branches and splitting into two translates in the middle. Stop each
term after seven doublings. This gives
\[
\begin{aligned}
 q\Delta_{47} &=p^6q^4(d_2+d_5)+p^4q^5d_5,\\
 p\Delta_{558}&=p^5q^5(d_1+d_4)+p^4q^6d_2+p^3q^7d_4.
\end{aligned}
\]
The same equations on the five coarse cells give
\[
 qd_1=pd_2,\quad pd_5=qd_4,\quad d_2=p(d_3+d_4),\quad d_4=q(d_2+d_3).
\]
The first two reduce the difference to $p^4q^6(d_4-d_2)$.
The last two give $(1-pq)(d_4-d_2)=(q-p)d_3$, and normalization gives
$d_3=pq/(1+pq)$. This proves \eqref{hpsgain}.

\paragraph{A periodic example.}
Hughes \cite[Proposition~10]{H} gives an explicit pair at $L=18/37$
for all subfair probabilities. At this cap the algorithm of
Section~\ref{binarysec}, reversing the first sign in a tie, gives
\[
 f=\frac{1098176828981}{2199023255520},\qquad \gamma=\frac5{18}.
\]
At $p=1/3$ a certified choice is
\[
 h=\frac{28381731701}{576460752295034880},\qquad
 \text{gain}\ \ge\frac{17782784}{5559060566555523}.
\]
One can verify the bound
by pairing the two endpoints of each interval in \eqref{firstgain}
using the same outcomes for 32 rounds. Order is preserved. A pair at
$(0,1)$ contributes one to the conditional difference, an equal pair
contributes zero, and each other pair contributes between zero and one.
Use the lower bound on the first difference and the upper bound on
the second. The same algorithm gives $\gamma=8/29$ at $L=29/59$ and
$\gamma=7/25$ at $L=50/101$.

\section{Further questions}
Theorem~\ref{uniform} allows the pair to depend on $p_0$. For each
rational $1/3<L<1/2$, can one choose a single pair that works throughout
$0<p<1/2$? The difficulty in extending the grid proof to
the fair endpoint is that the killing probability in Lemma~\ref{limit}
vanishes there. The orbit comparison in Proposition~\ref{binary}
avoids this difficulty for nondyadic limits above $7/15$.

The inclusion $K_L\subset\B_{L,p}$ gives a second question. For fixed
$p$, is the first-order dimension loss of $\B_{L,p}$ as $L\uparrow1/2$
the same as that of $K_L$ in \eqref{survivor}? The upper box estimate
in Section~\ref{size} uses a gap obtained from a strict improvement.
It gives no comparable lower bound on the dimension loss as the cap
varies.

\paragraph{AI disclosure.}
Christopher D. Long selected the problem and directed the research.
OpenAI ChatGPT and Codex developed the arguments, drafted the manuscript,
checked references, and wrote and ran the verification programs. The
text is primarily AI-generated. Separate implementations checked the
finite inequalities, digit transitions and numerical examples. The
analytic proofs have not been formally verified. Independent review is pending.

\end{document}